\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,xcolor,array,siunitx,microtype}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=7pt]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{1A1A1A}
\definecolor{ink2}{HTML}{5C5C5C}
\definecolor{hair}{HTML}{CFCFCF}
\definecolor{cblue}{HTML}{257DE0}
\definecolor{corange}{HTML}{F47230}
\definecolor{caqua}{HTML}{00A383}
\definecolor{cgold}{HTML}{B07A00}
\usepackage[colorlinks=true,linkcolor=cblue!65!black,citecolor=cblue!65!black,urlcolor=cblue!65!black]{hyperref}
\makeatletter
\renewcommand*\l@section[2]{\ifnum\c@tocdepth>\z@\addpenalty{-\@highpenalty}\addvspace{0.9em}%
  \setlength\@tempdima{1.8em}\begingroup\bfseries\parindent\z@\hyphenpenalty\@M\rightskip\@pnumwidth plus 5em\parfillskip-\@pnumwidth
  \leavevmode\advance\leftskip\@tempdima\hskip-\leftskip#1\nobreak\hfil
  \nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup\fi}
\renewcommand*\l@subsection[2]{\ifnum\c@tocdepth>\@ne\begingroup\setlength\@tempdima{2.3em}%
  \parindent\z@\leftskip1.8em\hyphenpenalty\@M\rightskip2.2em plus 5em\parfillskip-2.2em\relax
  \leavevmode\advance\leftskip\@tempdima\hskip-\@tempdima\relax#1\nobreak\hfil
  \nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup\fi}
\makeatother
\tikzset{
  >={Stealth[length=4.5pt,width=3.6pt]},
  axis/.style={ink2,line width=0.5pt,->},
  guide/.style={hair,line width=0.5pt},
  curve/.style={line width=1.1pt,line cap=round},
  lab/.style={font=\footnotesize,text=ink,inner sep=1.5pt},
  note/.style={font=\footnotesize,text=ink2,inner sep=1.5pt},
  dot/.style={circle,fill=#1,draw=white,line width=0.5pt,inner sep=1.5pt},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Otil}{\widetilde{O}}
\newcounter{algoline}

\newcommand{\prox}{\operatorname{prox}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\interior}{\operatorname{int}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cS}{\mathbb{S}}
\newcommand{\tr}{\operatorname{tr}}
\title{Long Steps for Every Self-Concordant Barrier}
\author{Xiaoyu Li\thanks{xiaoyulics@gmail.com}}
\date{January 2027}
\begin{document}
\maketitle

\begin{abstract}
Interior-point methods solve convex programs by following the central path of a self-concordant barrier. Let $\nu$ be the parameter of the barrier. A
short step decreases the path parameter by a factor $1-\Theta(1/\sqrt\nu)$ and needs a new matrix factorization, so the accuracy
$\varepsilon$ costs $O(\sqrt\nu\log(\nu/\varepsilon))$ factorizations. A long step decreases the path parameter by a constant factor; its classical bound is
$O(\nu)$ Newton steps with one factorization each. We show that for every self-concordant barrier a long step takes only
$O(\log\log\nu)$ factorizations, and $O(\nu)$ iterations that reuse each of them; an iteration solves one linear system with the factorized matrix and evaluates the proximal map of the barrier once. With steps that are longer by a factor $\log\nu$, the whole path takes
$O(\log(\nu/\varepsilon))$ factorizations.

The proof rests on one inequality. In the metric that the barrier has at a given point, the target on the central path is the fixed point of a nonexpansive map. One application of the map
decreases the squared distance to the fixed point by at least four times the symmetric Bregman distance between the iterate and the target. So even a slowly convergent iteration
reaches a point that is much closer to the target in the sense of interior-point methods, and the metric of this point is the next one to use.

For symmetric cones the method is deterministic, explicit, and needs no feasible starting point. It solves semidefinite programs with matrices of order $k$ with $O(\log(\rho/\varepsilon)+\log\log k)$ factorizations,
where $\rho-1$ is the sum of the traces of a primal and a dual solution; an iteration takes one eigenvalue decomposition and one linear system with a factorized matrix.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage

\section{Introduction}

Many problems of optimization can be written as
\begin{equation}\label{eq:cp}
\OPT=\inf\big\{c^\top x:\ Ax=b,\ x\in K\big\},
\end{equation}
with a closed convex set $K\subseteq\R^n$ and a matrix $A\in\R^{m\times n}$ of full row rank. In a linear program $K$ is the orthant, in a second-order cone program it is a product of cones
$\{(\mathsf v,\mathsf t):\norm{\mathsf t}\le\mathsf v\}$, and in a semidefinite program it is the cone of positive semidefinite matrices. Interior-point methods treat all these problems in the same way. They use a \emph{self-concordant barrier}
$\varphi$ of $K$, a convex function that tends to infinity at the boundary and whose second derivative changes slowly when it is measured in its own metric. Nesterov and Nemirovskii \cite{NN94} showed that one number, the parameter
$\nu$ of the barrier, controls the complexity. For the standard barriers it is $n$ for the orthant, twice the number of cones for second-order cones, and the order of the matrices for semidefinite programs.

\paragraph{Short and long steps.} For $\tau>0$ let $x_\tau$ be the minimizer of $c^\top x+\tau\varphi(x)$ over the points with $Ax=b$, the \emph{$\tau$-centre}. The centres form the \emph{central path}. They satisfy $c^\top x_\tau-\OPT\le\nu\tau$, so a method that follows the path
until $\tau\approx\varepsilon/\nu$ solves the problem to accuracy $\varepsilon$. Newton's method computes $x_{\tau'}$ from $x_\tau$. Each of its steps builds and factorizes the matrix $A\,\nabla^2\varphi(x)^{-1}A^\top$ at the current point $x$, and this is usually the expensive part.

A \emph{short step} takes $\tau'=(1-\Theta(1/\sqrt\nu))\,\tau$. Then one Newton step suffices, and the accuracy $\varepsilon$ takes $O(\sqrt\nu\log(\nu/\varepsilon))$ factorizations. A \emph{long step} takes, say, $\tau'=\tau/2$. Implementations prefer long steps, because a few Newton steps usually suffice for
each of them. The worst-case bound is different: $O(\nu)$ Newton steps for one long step \cite[Proposition~3.2.5]{NN94}, which is worse than the $\sqrt\nu$ short steps that reach the same point.

For linear programs this gap has been closed. Jiang, Kyng and Z\"ocklein \cite{JKZ26} and Song \cite{Song26} showed independently that logarithmically many matrix inversions suffice, with steps that decrease $\tau$ by a constant factor. The methods for linear programs, and their extensions to quadratic programs
\cite{Companion} and to products of convex sets of bounded dimension \cite{LiERM}, compute the next centre by updates of single coordinates or small blocks. The cone of positive semidefinite matrices has no such blocks. For matrices of large order it is not even the projection of an affine slice of a product of cones of bounded dimension, for
any number of factors; this follows from a theorem of Saunderson \cite[Theorem~1.4]{Saunderson20}. Is there a cheap long step for every barrier?

\paragraph{The result.} A \emph{frame} is a point $d$ in the interior of $K$ together with $\nabla\varphi(d)$, $\nabla^2\varphi(d)^{\pm1/2}$ and the factorization of $A\,\nabla^2\varphi(d)^{-1}A^\top$. An \emph{iteration} in the frame $d$ solves one linear system with this matrix, multiplies $O(1)$ vectors by $A$, $A^\top$ and $\nabla^2\varphi(d)^{\pm1/2}$, and
evaluates one \emph{proximal map} of the barrier: for given $v$ it minimizes $\varphi(x)+\frac12\norm{x-v}_d^2$, where $\norm u_d^2=\ip{\nabla^2\varphi(d)u}u$. We call $d$ \emph{near} the $\tau$-centre if $\ip{\nabla\varphi(d)-\nabla\varphi(x_\tau)}{d-x_\tau}\le\frac1{100}$; such a point need not satisfy $Ad=b$.

\begin{theorem}[Long steps for every barrier]\label{thm:main}
Let $K$ be a closed convex set with nonempty interior that contains no line, let $\varphi$ be a self-concordant barrier for $K$ with parameter $\nu\ge3$, and suppose that \eqref{eq:cp} has a $\tau$-centre for every $\tau>0$.
\begin{enumerate}
\item[(a)] From a point near the $\tau$-centre one computes a point near the $\frac\tau2$-centre with $O(\log\log\nu)$ frames and $O(\nu)$ iterations in each of them.
\item[(b)] From a point near the $\tau_0$-centre and for $0<\varepsilon\le\tau_0$ one computes a point $x$ in the interior of $K$ with
\[
Ax=b\qquad\text{and}\qquad c^\top x\le\OPT+\varepsilon
\]
with $O\big(\log\frac{\nu\tau_0}\varepsilon\big)$ frames and $O(\nu\log\nu)$ iterations in each of them.
\end{enumerate}
\end{theorem}

A barrier with parameter $\nu$ also has every larger parameter, so $\nu\ge3$ is no restriction; it makes $\log\log\nu$ positive. The $\tau$-centres exist if and only if some $x\in\interior K$ has $Ax=b$ and the set of optimal solutions is nonempty and bounded. The number of iterations in a frame does not depend on the dimension, on the data or on the
accuracy.

An iteration costs one proximal map. This map has a closed form for symmetric cones, and for a barrier that is a sum over small blocks it consists of problems of bounded dimension. In general it is a strictly convex problem in $\R^n$ without constraints, and the theorem counts how often it is solved (\autoref{sec:step}).

Part~(a) holds more generally for a monotone affine relation between $x$ and a dual variable (\autoref{thm:step}), which includes convex quadratic objectives and monotone complementarity problems. Part~(b) uses steps $\tau'=\tau/(1+\log\nu)$. Smaller factors need fewer iterations and more frames, down to the constant number of iterations at the length of a short step
(\autoref{tab:tradeoff}). Larger factors need still fewer frames, but the number of iterations grows linearly with the factor.

\begin{table}[t]
\caption{Frames and iterations for the whole path, as a function of the factor $\kappa=\tau/\tau'$ of one step, for $\varepsilon\le\tau_0$. Here $\Lambda=\log(\nu\tau_0/\varepsilon)$, and constant factors are omitted.}\label{tab:tradeoff}
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
factor $\kappa$ & frames & iterations per frame & \\
\midrule
$1+1/\sqrt\nu$ & $\sqrt\nu\,\Lambda$ & $1$ & as many frames as short steps\\
$1+1/J$, $1\le J\le\sqrt\nu$ & $J\,\Lambda\log\log\nu$ & $\nu/J^2$ & between the two\\
$2$ & $\Lambda\log\log\nu$ & $\nu$ & long steps, \autoref{thm:main}(a)\\
$1+\log\nu$ & $\Lambda$ & $\nu\log\nu$ & \autoref{thm:main}(b)\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Symmetric cones.} For the orthant, second-order cones, positive semidefinite matrices and their products the proximal map has a closed form, and the self-dual embedding of Ye, Todd and Mizuno \cite{YTM94} provides a starting point. Let $K$ be a symmetric cone of rank $\nu\ge3$ with identity $e$ and inner product
$\ip x{x'}=\tr(x\circ x')$; these terms are explained in \autoref{sec:sym}. Norms and the adjoint $A^\top$ of $A$ belong to this inner product, so $\ip{A^\top y}x=y^\top Ax$. For the cone $K=\cS^k_+$ of positive semidefinite matrices of order $k$ they are the number $k$, the identity matrix and $\tr(XX')$.

\begin{theorem}[Symmetric cones without a starting point]\label{thm:sym}
Let $A$ have full row rank, and suppose that $\min\{\ip cx:Ax=b,\ x\in K\}$ and its dual $\max\{b^\top y:A^\top y+s=c,\ s\in K\}$ have optimal solutions $x^\star$ and $(y^\star,s^\star)$ with equal values. Let $\rho=1+\ip e{x^\star+s^\star}$ and
$0<\varepsilon\le\frac12$. One can compute $x$, $s$ in the interior of $K$ and a vector $y$ with
\[
\norm{Ax-b}\le\varepsilon\,\norm{Ae-b},\qquad \norm{c-A^\top y-s}\le\varepsilon\,\norm{c-e},\qquad \ip cx-b^\top y\le\varepsilon\,\big(1+|\ip ce|\big)
\]
with $O\big(\log\frac\rho\varepsilon+\log\log\nu\big)$ frames and $O(\nu\log\nu)$ iterations in each of them. The number $\rho$ need not be known.
\end{theorem}

\begin{corollary}[Semidefinite programs]\label{cor:sdp}
For $\min\{\tr CX:\tr A_iX=b_i\ (i\le m),\ X\succeq0\}$ with matrices of order $k\ge3$ and linearly independent $A_i$, the frames and iterations of \autoref{thm:sym} are as follows. A frame is given by a positive definite matrix $P$ and a positive number, and it needs one factorization, of the matrix
$\big(\tr(A_iPA_jP)\big)_{ij}$. An iteration takes one eigenvalue decomposition of order $k$ and $O(mk^2+m^2+k^3)$ further operations. With classical matrix algebra the total time is
\[
O\Big(\big(m^2k^2+(mk^3+k^4)\log k\big)\Big(\log\frac\rho\varepsilon+\log\log k\Big)\Big).
\]
\end{corollary}

Time is counted in arithmetic operations on real numbers, with $O(k^3)$ operations for an eigenvalue decomposition; \autoref{sec:inexact} treats errors in the iterations. For dense $A_i$ and $m\ge k$, the time for one factorization is of order $mk^3+m^2k^2$, and all iterations together cost at most $O(\log k)$ times as
much as the factorizations. Short-step methods that update the matrix and its inverse reach this time as well, up to polylogarithmic factors (\autoref{sec:related}); here logarithmically many factorizations suffice. The bound on $\ip cx-b^\top y$ in \autoref{thm:sym} is one-sided: $x$ and $y$ satisfy their equations only approximately, and the difference is at least $-O(\varepsilon\rho)(1+|\ip ce|)$.

\paragraph{The idea.} Fix a target $\tau$ and a frame $d$. Measure $x$ in the metric of $\nabla^2\varphi(d)$ and the dual variable $s$, divided by $\tau$, in the dual metric, and write $\xi$ and $\sigma$ for the measured vectors. Two conditions define the centre. The pair $(\xi,\sigma)$ satisfies linear equations, and
$\sigma=-\nabla g(\xi)$ for the barrier $g$ in the new coordinates. In Minty's variable $z=\xi-\sigma$ both conditions become reflections, and the centre becomes the fixed point $a$ of a nonexpansive map $N$. An iteration with $N$ needs only the factorization of the frame. Its convergence is slow. With Halpern's iteration the residual $\norm{z-N(z)}$ after $T$ iterations is of order $\norm{z_0-a}/T$, and the
distance of the iterate from $a$ may stay large.

For an interior-point method this is enough. What matters there is the distance in the metric of the \emph{new} point, and it is controlled by the symmetric Bregman distance
\[
D(x)=\ip{\nabla\varphi(x)-\nabla\varphi(x_\tau)}{x-x_\tau}.
\]
Every $z$ determines a point $x$ in the interior of $K$, and for this point we prove in two lines that
\begin{equation}\label{eq:energy}
D(x)\ \le\ \tfrac14\Big(\norm{z-a}^2-\norm{N(z)-a}^2\Big),
\end{equation}
with equality for \eqref{eq:cp} (\autoref{lem:energy}). The distance of $x$ from the centre is the energy that one application of $N$ loses. An orbit that starts with the energy $R^2=\norm{z_0-a}^2$ cannot lose much in every step, so it contains points near the centre. Halpern's iteration makes this precise for its last point: $D\le R^2/(4(T+1))$
after $T$ iterations. In turn $R\le2(D+\sqrt D)$ with the distance $D$ of the frame itself. So a change of the frame improves the bound quadratically, and doubly logarithmically many frames suffice (\autoref{fig:loop}). The first frame has $D=O(\nu)$, and this is where the number $O(\nu)$ of iterations comes from.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,bx/.style={draw=ink2,line width=0.5pt,rounded corners=2pt,align=center,inner sep=5pt,font=\small}]
\node[bx] (d) at (0,0) {frame $d$\\ factorization};
\node[bx] (r) at (6.2,0) {$T$ iterations of $N$\\ same factorization};
\node[bx] (x) at (12,0) {point $x$};
\draw[->,ink2] (d)--node[above,note]{$\norm{z_0-a}\le2(D+\sqrt D)$} node[below,note]{\autoref{lem:frame}}(r);
\draw[->,ink2] (r)--node[above,note]{$D(x)\le\frac{\norm{z_0-a}^2}{4(T+1)}$} node[below,note]{\autoref{lem:halpern}}(x);
\draw[->,ink2] (x.south) -- ++(0,-0.75) -| (d.south);
\node[note] at (6.2,-1.35) {$d\leftarrow x$: a near point is a good frame};
\end{tikzpicture}
\caption{One long step, for a fixed target on the central path. Here $D$ is the symmetric Bregman distance from the frame to the target. With $T+1\ge10\nu$ it goes from $O(\nu)$ down to $\frac1{100}$ in
$O(\log\log\nu)$ rounds.}\label{fig:loop}
\end{figure}

\paragraph{Organization.} \autoref{sec:setting} contains the facts about barriers and the central path. \autoref{sec:frame} derives the fixed-point equation and proves \eqref{eq:energy}. \autoref{sec:step} proves \autoref{thm:main} and treats inexact iterations. \autoref{sec:sym} proves \autoref{thm:sym} and
\autoref{cor:sdp}. \autoref{sec:exp} reports experiments, and \autoref{sec:related} discusses related work and open problems.

\section{Barriers and the central path}\label{sec:setting}

\subsection{Self-concordant barriers}

Let $K\subseteq\R^n$ be a closed convex set with nonempty interior that contains no line, and let $\varphi$ be a self-concordant barrier for $K$ with parameter $\nu$ \cite{NN94}. The conditions on the parameter hold for every larger number too, and we assume $\nu\ge3$. For $x\in\interior K$ let
\[
\norm u_x=\ip{\nabla^2\varphi(x)u}u^{1/2},\qquad \norm w_x^*=\ip{\nabla^2\varphi(x)^{-1}w}w^{1/2}.
\]
We use the following facts for $x,x'\in\interior K$ \cite{NN94}. The parameter bounds the gradient,
\begin{equation}\label{eq:nu}
\ip{\nabla\varphi(x)}u^2\le\nu\,\norm u_x^2\quad(u\in\R^n),\qquad \ip{\nabla\varphi(x)}{v-x}\le\nu\quad(v\in K).
\end{equation}
For $\delta=\norm{x'-x}_x$, and also for $\delta=\norm{\nabla\varphi(x')-\nabla\varphi(x)}^*_x$,
\begin{equation}\label{eq:sc}
\ip{\nabla\varphi(x')-\nabla\varphi(x)}{x'-x}\ \ge\ \frac{\delta^2}{1+\delta} ;
\end{equation}
the second case is the first one for the conjugate $\varphi^*$, which is self-concordant. If $\norm{x'-x}_x<1$, then
\begin{equation}\label{eq:dikin}
\big(1-\norm{x'-x}_x\big)\norm u_x\le\norm u_{x'}\le\frac{\norm u_x}{1-\norm{x'-x}_x},
\end{equation}
the same inequalities hold for the dual norms, and every $x'\in\R^n$ with $\norm{x'-x}_x<1$ lies in $\interior K$.

\subsection{Monotone affine relations}

The dual variable of \eqref{eq:cp} is $s=c-A^\top y$. It is convenient to forget $y$ and to describe a problem by the set of all pairs $(x,s)$. Let $\cL\subseteq\R^n\times\R^n$ be an affine space of dimension $n$ that is \emph{monotone}:
\[
\ip{x-x'}{s-s'}\ge0\qquad\text{for all }(x,s),(x',s')\in\cL .
\]
The program \eqref{eq:cp} has the relation
\begin{equation}\label{eq:Lprog}
\cL=\{(x,s):\ Ax=b,\ s=c-A^\top y\text{ for some }y\in\R^m\},
\end{equation}
for which all these inner products are $0$; we call such a relation \emph{skew}. A convex quadratic objective and monotone complementarity problems give relations that are not skew.

For $\tau>0$ the \emph{$\tau$-centre} is the pair $(x_\tau,s_\tau)\in\cL$ with $x_\tau\in\interior K$ and $s_\tau=-\tau\nabla\varphi(x_\tau)$. For \eqref{eq:Lprog} this is the optimality condition of the minimizer $x_\tau$ of the introduction. We assume that the $\tau$-centre exists for every $\tau>0$. It is unique, because $\nabla\varphi$ is strictly monotone.

If $K$ is a cone, we assume in addition that $\varphi$ is logarithmically homogeneous, $\varphi(rx)=\varphi(x)-\nu\log r$ for $r>0$. Then $-\nabla\varphi$ maps $\interior K$ onto the interior of the dual cone $K^*$, and $\ip{-\nabla\varphi(x)}x=\nu$. For cones the centres exist under the usual condition.

\begin{lemma}[Existence]\label{lem:exist}
Let $K$ be a cone and let $\cL$ contain a pair $(\hat x,\hat s)$ with $\hat x\in\interior K$, $\hat s\in\interior K^*$. Then the $\tau$-centre exists for every $\tau>0$.
\end{lemma}
\begin{proof}
The relation $\cL$ is a maximal monotone operator, because its dimension is $n$, and $\hat x$ is an interior point of the domain of $\nabla\varphi$. So for $\beta>0$ the sum of $\cL$, $\tau\nabla\varphi$ and $\beta(x-\hat x)$ is maximal and strongly monotone \cite{BC17}, and it has a zero $x_\beta$: with
$s_\beta=-\tau\nabla\varphi(x_\beta)-\beta(x_\beta-\hat x)$ we have $(x_\beta,s_\beta)\in\cL$. Monotonicity for this pair and $(\hat x,\hat s)$ gives $\tau\ip{\nabla\varphi(x_\beta)}{x_\beta-\hat x}\le\ip{-\hat s}{x_\beta-\hat x}$, and by convexity
\[
\varphi(x_\beta)+\tfrac1\tau\ip{\hat s}{x_\beta}\ \le\ \varphi(\hat x)+\tfrac1\tau\ip{\hat s}{\hat x}.
\]
Since $\hat s\in\interior K^*$, this describes a compact subset of $\interior K$. A limit point of $x_\beta$ for $\beta\to0$ is the $\tau$-centre.
\end{proof}

\subsection{The distance to the centre}

For $x\in\interior K$ let
\[
D_\tau(x)=\ip{\nabla\varphi(x)-\nabla\varphi(x_\tau)}{x-x_\tau}\ \ge\ 0 .
\]
This is the sum of the two Bregman distances of $\varphi$ between $x$ and $x_\tau$. By \eqref{eq:sc} it bounds the distance of $x$ from $x_\tau$ and the distance of the gradients, both in the metric of $x$. A point is near the $\tau$-centre if $D_\tau(x)\le\frac1{100}$. The next lemma bounds the movement of the target when $\tau$ changes.

\begin{lemma}[The movement of the centre]\label{lem:move}
For $\kappa\ge1$ and $\tau'=\tau/\kappa$,
\[
D_{\tau'}(x_\tau)\ \le\ \frac{(\kappa-1)^2}\kappa\,\nu .
\]
\end{lemma}
\begin{proof}
Let $x=x_\tau$, $x'=x_{\tau'}$ and $D=D_{\tau'}(x_\tau)$. Monotonicity of $\cL$ gives $\ip{x'-x}{-\tau'\nabla\varphi(x')+\tau\nabla\varphi(x)}\ge0$, and hence
\[
D=\ip{x'-x}{\nabla\varphi(x')-\nabla\varphi(x)}\ \le\ (\kappa-1)\,\alpha,\qquad \alpha=\ip{\nabla\varphi(x)}{x'-x}.
\]
If $\alpha\le0$, then $D=0$. Let $\alpha>0$, and let $f(r)=\varphi(x+r(x'-x))$ for $0\le r\le1$. By \eqref{eq:nu}, $f'^2\le\nu f''$, so $f'\ge\alpha$ and $(-1/f')'\ge1/\nu$ on $[0,1]$, and therefore $\frac1\alpha-\frac1{f'(1)}\ge\frac1\nu$. This gives $\alpha<\nu$ and $f'(1)\ge\frac{\alpha\nu}{\nu-\alpha}$, that is,
\[
D=f'(1)-f'(0)\ \ge\ \frac{\alpha^2}{\nu-\alpha}.
\]
The two bounds together give $\alpha\le(\kappa-1)(\nu-\alpha)$, so $\alpha\le\frac{\kappa-1}\kappa\,\nu$ and $D\le(\kappa-1)\,\alpha\le\frac{(\kappa-1)^2}\kappa\,\nu$.
\end{proof}

\section{The frame equation and its energy}\label{sec:frame}

Fix the target $\tau$ and a frame $d\in\interior K$. Let $H=\nabla^2\varphi(d)$ and
\begin{equation}\label{eq:scale}
\xi=H^{1/2}x,\qquad \sigma=\tfrac1\tau H^{-1/2}s,\qquad g(\xi)=\varphi(H^{-1/2}\xi).
\end{equation}
Inner products are only scaled, $\ip{x-x'}{s-s'}=\tau\ip{\xi-\xi'}{\sigma-\sigma'}$, so the image $\cL_d$ of $\cL$ is a monotone affine space of dimension $n$. The $\tau$-centre corresponds to the pair in $\cL_d$ with $\sigma=-\nabla g(\xi)$.

\paragraph{The barrier as a reflection.} For every $z\in\R^n$ there is exactly one $\xi$ in the domain of $g$ with $\xi+\nabla g(\xi)=z$, the minimizer $\prox_g(z)$ of $g(\xi)+\frac12\norm{\xi-z}^2$. So the pairs $(\xi,-\nabla g(\xi))$ are parametrized by Minty's variable $z=\xi-\sigma\in\R^n$ \cite{Minty62}, and
\[
F(z)=\xi+\sigma=2\prox_g(z)-z
\]
is nonexpansive. We say that the pair $(\xi,\sigma)$ and the point $x=H^{-1/2}\xi\in\interior K$ \emph{belong} to $z$.

\paragraph{The linear equations as a contraction.} If $(\xi,\sigma)$ is a difference of two pairs in $\cL_d$, then $\norm{\xi-\sigma}^2=\norm{\xi+\sigma}^2-4\ip\xi\sigma\le\norm{\xi+\sigma}^2$. In particular $\xi+\sigma=0$ implies $\xi=\sigma=0$, and since $\cL_d$ has dimension $n$ there are a matrix $\Gamma$ with $\norm\Gamma\le1$ and a
vector $h$ with
\begin{equation}\label{eq:C}
(\xi,\sigma)\in\cL_d\iff\xi-\sigma=\Gamma(\xi+\sigma)+h .
\end{equation}
If $\cL$ is skew, then $\Gamma$ is orthogonal. For \eqref{eq:Lprog}, $\Gamma=2\Pi-I$ with the orthogonal projection $\Pi$ onto the kernel of $AH^{-1/2}$; an application of $\Gamma$ takes one linear system with the matrix $AH^{-1}A^\top$. For a general relation a frame is the point $d$ with a factorization that serves to apply $\Gamma$.

Both conditions together say that the variable $a$ of the $\tau$-centre is the fixed point of the nonexpansive map
\begin{equation}\label{eq:N}
N(z)=\Gamma F(z)+h .
\end{equation}

\begin{lemma}[The energy lemma]\label{lem:energy}
Let $x$ belong to $z$, and let $G(z)=z-N(z)$. Then
\[
D_\tau(x)\ \le\ \tfrac14\Big(\norm{z-a}^2-\norm{N(z)-a}^2\Big)\ =\ \tfrac12\ip{G(z)}{z-a}-\tfrac14\norm{G(z)}^2 ,
\]
with equality if $\cL$ is skew.
\end{lemma}
\begin{proof}
Let $(\xi,\sigma)$ belong to $z$ and $(\xi',\sigma')$ to $a$. Then $\norm{N(z)-a}=\norm{\Gamma(F(z)-F(a))}\le\norm{F(z)-F(a)}$, with equality if $\Gamma$ is orthogonal, and
\[
\norm{z-a}^2-\norm{F(z)-F(a)}^2=\norm{(\xi-\xi')-(\sigma-\sigma')}^2-\norm{(\xi-\xi')+(\sigma-\sigma')}^2=-4\ip{\xi-\xi'}{\sigma-\sigma'} .
\]
Here $-\ip{\xi-\xi'}{\sigma-\sigma'}=\ip{\xi-\xi'}{\nabla g(\xi)-\nabla g(\xi')}=D_\tau(x)$. The second form is the identity $\norm p^2-\norm{p-G}^2=2\ip pG-\norm G^2$ for $p=z-a$.
\end{proof}

So if the point of $z$ is far from the centre, one application of $N$ brings $z$ closer to $a$. For the plain iteration $z_{t+1}=N(z_t)$ the sum of all distances $D_\tau(x_t)$ is at most $\frac14\norm{z_0-a}^2$, and the best of $T$ points has distance at most $\norm{z_0-a}^2/(4T)$. The distances are not computable without the centre. We therefore use an
iteration that has the same bound for its last point.

\begin{lemma}[Halpern's iteration]\label{lem:halpern}
Let $z_{t+1}=\frac1{t+2}z_0+\frac{t+1}{t+2}N(z_t)$ for $t\ge0$, and $R=\norm{z_0-a}$. Then for every $T\ge0$
\[
\norm{G(z_T)}\le\frac{2R}{T+1},\qquad\norm{z_T-a}\le R,\qquad D_\tau(x_T)\le\frac{R^2}{4(T+1)},
\]
where $x_T$ belongs to $z_T$.
\end{lemma}
\begin{proof}
Write $G_t=G(z_t)$. Since $N$ is nonexpansive, $\ip{G(z)-G(z')}{z-z'}\ge\frac12\norm{G(z)-G(z')}^2$ for all $z,z'$. Let $W_t=(t+1)\ip{G_t}{z_0-z_t}-\frac12t(t+1)\norm{G_t}^2$. The iteration gives $(t+2)(z_{t+1}-z_t)=(z_0-z_t)-(t+1)G_t$, and a direct computation shows
\[
W_{t+1}-W_t=(t+1)(t+2)\Big(\ip{G_{t+1}-G_t}{z_{t+1}-z_t}-\tfrac12\norm{G_{t+1}-G_t}^2\Big)\ge0 .
\]
As $W_0=0$, we get $\ip{G_T}{z_0-z_T}\ge\frac T2\norm{G_T}^2$. Together with $\ip{G_T}{z_T-a}\ge\frac12\norm{G_T}^2$ this is $\ip{G_T}{z_0-a}\ge\frac{T+1}2\norm{G_T}^2$, which implies the first bound. The second bound follows by induction. For the third, \autoref{lem:energy} gives
\[
D_\tau(x_T)\le\tfrac12\ip{G_T}{z_0-a}-\tfrac12\ip{G_T}{z_0-z_T}-\tfrac14\norm{G_T}^2\le\tfrac12R\norm{G_T}-\tfrac{T+1}4\norm{G_T}^2\le\frac{R^2}{4(T+1)}. \qedhere
\]
\end{proof}

The first bound is due to Lieder \cite{Lieder21}. In a frame $d$ we always start from the variable of $d$ itself,
\begin{equation}\label{eq:start}
z_0=H^{1/2}d+H^{-1/2}\nabla\varphi(d),
\end{equation}
to which the point $d$ belongs.

\begin{lemma}[A near point is a good frame]\label{lem:frame}
In the frame $d$, $\norm{z_0-a}\le\norm{d-x_\tau}_d+\norm{\nabla\varphi(d)-\nabla\varphi(x_\tau)}_d^*\le2\big(D+\sqrt D\big)$ for $D=D_\tau(d)$.
\end{lemma}
\begin{proof}
We have $z_0-a=H^{1/2}(d-x_\tau)+H^{-1/2}(\nabla\varphi(d)-\nabla\varphi(x_\tau))$. By \eqref{eq:sc} each of the two norms is a number $\delta\ge0$ with $\delta^2\le D(1+\delta)$, so $\delta\le\frac12\big(D+\sqrt{D^2+4D}\big)\le D+\sqrt D$.
\end{proof}

\section{The long step}\label{sec:step}

\subsection{One step}

\begin{theorem}[One step]\label{thm:step}
Let $\cL$ be a monotone affine relation of dimension $n$ for which all $\tau$-centres exist. Let $\kappa>1$, $\tau'=\tau/\kappa$, and let $E\ge3$ satisfy $E\ge\frac{(\kappa-1)^2}\kappa\nu$. Given $d$ with $D_\tau(d)\le\frac1{100}$, one computes $d'$ with $D_{\tau'}(d')\le\frac1{100}$ with $O(\log\log E)$ frames and $\lceil10E\rceil$ evaluations of $N$ in
each of them.
\end{theorem}
\begin{proof}
The target is $\tau'$ in all frames. The first frame is $d$; the next frame is the point that belongs to the last iterate. We use $T+1=\lceil10E\rceil$ in \autoref{lem:halpern}.

\emph{First frame.} Let $u=x_\tau$ and $u'=x_{\tau'}$. By \eqref{eq:sc}, the numbers $\norm{d-u}_u$, $\norm{d-u}_d$ and $\norm{\nabla\varphi(d)-\nabla\varphi(u)}_d^*$ are at most $0.106$. By \autoref{lem:move}, $D_{\tau'}(u)\le E$, and \autoref{lem:frame} for the frame $u$ gives
$\norm{u-u'}_u+\norm{\nabla\varphi(u)-\nabla\varphi(u')}_u^*\le2(E+\sqrt E)\le4E$. By \eqref{eq:dikin} the norms at $d$ are larger by at most the factor $1/(1-0.106)\le1.12$. So $R=\norm{z_0-a}\le2\cdot0.106+1.12\cdot4E\le4.7E$, and the new point has the distance $D_1\le\frac{(4.7E)^2}{40E}\le0.56E$.

\emph{Later frames.} Let $D_j$ be the distance $D_{\tau'}$ of the $j$-th new point. Lemmas~\ref{lem:frame} and~\ref{lem:halpern} give
\begin{equation}\label{eq:rec}
D_{j+1}\le\frac{(D_j+\sqrt{D_j})^2}{T+1}\le\frac{D_j^2+D_j}{5E}.
\end{equation}
While $D_j\ge1$, the right side is at most $\frac{2D_j^2}{5E}$, so $q_j=\frac{2D_j}{5E}$ satisfies $q_{j+1}\le q_j^2$ and $q_1\le0.23$. Hence $D_j\le1$ after $O(\log\log E)$ frames. From then on $D_{j+1}\le\frac25D_j$, and a constant number of further frames gives $D_j\le\frac1{100}$.
\end{proof}

The number of frames is known in advance, so the method needs no test. By the bounds for $D_1$ and $D_{j+1}$ in the proof, five frames suffice for every $E\le10^{12}$.

\subsection{A pair in the relation}

The point $d'$ is near the centre, but it satisfies the linear equations only approximately. One more frame corrects this.

\begin{lemma}[A pair in $\cL$]\label{lem:round}
Let $D_\tau(d)\le\frac1{100}$. The frame $d$ with the target $\tau$ and $40$ evaluations of $N$ give a pair $(x,s)\in\cL$ with $x\in\interior K$ and
\[
\norm{x-x_\tau}_{x_\tau}\le0.26,\qquad \tfrac1\tau\norm{s-s_\tau}^*_{x_\tau}\le0.26 .
\]
If $K$ is a cone, then $s\in\interior K^*$.
\end{lemma}
\begin{proof}
Let $T+1=40$ and let $(\xi,\sigma)$ belong to $z_T$ and $(\xi',\sigma')$ to $a$. \autoref{lem:frame} gives $R\le0.22$, and $G=G(z_T)$ has $\norm G\le0.011$. The pair $(\xi-\frac G2,\sigma+\frac G2)$ has the sum $F(z_T)$ and the difference $z_T-G=N(z_T)$; by \eqref{eq:C} it lies in $\cL_d$. Since $\xi$ and $-\sigma$ are $\prox_g(z_T)$ and
$z_T-\prox_g(z_T)$, both $\norm{\xi-\xi'}$ and $\norm{\sigma-\sigma'}$ are at most $\norm{z_T-a}\le0.22$. So the two parts of the pair have distance at most $0.226$ from $\xi'$ and $\sigma'$. By \eqref{eq:sc} and \eqref{eq:dikin} the norms at $x_\tau$ and at $d$ differ by a factor at most $1.12$, which gives $0.26$. This is smaller than $1$, so
$x\in\interior K$; for a cone the same argument applies to $s$ and the barrier $\varphi^*(-\,\cdot\,)$ of $K^*$.
\end{proof}

\subsection{Proof of \autoref{thm:main}}

Part~(a) is \autoref{thm:step} with $\kappa=2$ and $E=\nu$.

For part~(b) let $\kappa=1+\log\nu$ and $E=\kappa\nu$, and apply \autoref{thm:step} repeatedly until $\tau\le\frac\varepsilon{2\nu}$. Then \autoref{lem:round} gives a pair $(x,s)\in\cL$. Its point $x$ satisfies $Ax=b$ and lies in $\interior K$. For every $v\in K$ with $Av=b$ we have $\ip{s_\tau}{x_\tau-v}=\ip c{x_\tau-v}$, because $c-s_\tau$ is in the range of $A^\top$, and by \eqref{eq:nu}
\[
c^\top x_\tau-c^\top v=\tau\ip{\nabla\varphi(x_\tau)}{v-x_\tau}\le\tau\nu,\qquad
c^\top x-c^\top x_\tau=-\tau\ip{\nabla\varphi(x_\tau)}{x-x_\tau}\le0.26\,\tau\sqrt\nu .
\]
So $c^\top x\le\OPT+1.26\,\tau\nu\le\OPT+\varepsilon$.

The number of steps is at most $1+\log\frac{2\nu\tau_0}\varepsilon/\log\kappa$, and a step has $O(\log\log\kappa\nu)=O(\log\kappa)$ frames. So there are $O\big(\log\kappa+\log\frac{\nu\tau_0}\varepsilon\big)$ frames, and the first term is at most a constant times the second one, because $\varepsilon\le\tau_0$. Every frame has $O(\kappa\nu)=O(\nu\log\nu)$ iterations. \qed

\medskip
The same computation with other factors $\kappa$ gives \autoref{tab:tradeoff}: for $\kappa=1+1/J$ one can take $E=3\nu/J^2$, and the path has $O(J\log\frac{\nu\tau_0}\varepsilon)$ steps.

\paragraph{The starting point.} \autoref{thm:main} starts near the central path. For symmetric cones \autoref{sec:sym} constructs the start. For a general barrier, suppose that the feasible set is bounded and that a point $\hat x\in\interior K$ with $A\hat x=b$ is known. Then $\hat x$ is the $1$-centre for the objective $\ip{-\nabla\varphi(\hat x)}x$. For increasing $\tau$ the centres of this objective and those of \eqref{eq:cp} tend to the same point, the analytic centre of the feasible set. So one follows the first path for
increasing $\tau$ until its point is near a centre of \eqref{eq:cp}, and then the second path for decreasing $\tau$ \cite[Section~3.2]{NN94}. \autoref{thm:step} also holds for $\tau'=\kappa\tau$, because $D_{\tau'}(x_\tau)=D_\tau(x_{\tau'})$ and so \autoref{lem:move} bounds both.

\paragraph{The proximal map.} For a barrier that is a sum over blocks of bounded dimension, such as the barriers of exponential and power cones, the metric of a frame is block-diagonal, and $\prox_g$ consists of strictly convex problems of bounded dimension. For a polyhedron $\{x:Bx\ge b'\}$ one introduces the slack $Bx-b'$ and uses the barrier of the
orthant, whose proximal map has a closed form. For a general barrier $\prox_g$ is a strictly convex problem in $\R^n$ without constraints; Newton's method for it factorizes matrices of order $n$, which do not involve $A$.

\subsection{Inexact iterations}\label{sec:inexact}

\begin{lemma}[Errors in the iteration]\label{lem:inexact}
Let $\tilde z_0=z_0$ and $\norm{\tilde z_{t+1}-\frac1{t+2}z_0-\frac{t+1}{t+2}N(\tilde z_t)}\le\eta$ for $0\le t<T$, and let $R=\norm{z_0-a}$. Then the point $\tilde x_T$ that belongs to $\tilde z_T$ has
\[
D_\tau(\tilde x_T)\le\frac{R^2}{4(T+1)}+\eta TR+\tfrac12(\eta T)^2,\qquad\norm{G(\tilde z_T)}\le\frac{2R}{T+1}+2\eta T .
\]
If instead of $\prox_g(z)$ a point $\tilde\xi$ is used with $\norm{\tilde\xi+\nabla g(\tilde\xi)-z}\le\eta'$, then $\tilde\xi=\prox_g(z')$ for some $z'$ with $\norm{z'-z}\le\eta'$, and the computed value of $F(z)$ has an error of at most $2\eta'$.
\end{lemma}
\begin{proof}
Let $z_t$ be the exact iterates. Since $N$ is nonexpansive, $\norm{\tilde z_t-z_t}\le\eta t$. This gives the bound for $G$, because $G$ is Lipschitz with constant $2$. Both $\norm{z-a}$ and $\norm{N(z)-a}$ change by at most $\eta T$ and are at most $R$ at $z_T$, so the middle expression of \autoref{lem:energy} changes by at most
$\frac14\cdot2\eta T(2R+\eta T)$. For the last statement let $z'=\tilde\xi+\nabla g(\tilde\xi)$; $\prox_g$ is nonexpansive, and $F=2\prox_g-I$.
\end{proof}

Let $\eta\le10^{-3}/(T\max\{1,R\})$. Then the additional terms in the bound for $D_\tau$ are at most $0.0015$, the recursion in the proof of \autoref{thm:step} ends with $D_{j+1}\le\frac25D_j+0.0015$, and its conclusion holds with the same constant $\frac1{100}$. If the proximal map is inexact at the last iterate as well, $\eta T$ becomes $\eta T+\eta'$ in the bound for $D_\tau$. So it suffices that every evaluation of $N$ has an absolute error of order $1/E^2$. The working
precision that this needs depends on the condition of the matrix of the frame.

\section{Symmetric cones}\label{sec:sym}

\subsection{The explicit form of an iteration}

A symmetric cone is the cone of squares of a Euclidean Jordan algebra with product $x\circ x'$ and identity $e$ \cite{FK94}. Every element has a spectral decomposition $x=\sum_{i=1}^\nu\lambda_i(x)\,p_i$ with real eigenvalues $\lambda_i(x)$ and primitive orthogonal idempotents $p_i$ with the sum $e$. The number $\nu$ is the \emph{rank}, $\tr x=\sum_i\lambda_i(x)$, $\det x=\prod_i\lambda_i(x)$, and functions of one variable
are applied to the eigenvalues. The cone consists of the elements with $\lambda_i(x)\ge0$ for all $i$. It is self-dual for the inner product $\ip x{x'}=\tr(x\circ x')$, and $\ip ee=\nu$. The main examples are the following.
\begin{itemize}
\item For $\R^n_+$ the product is taken entrywise, $e$ is the vector of ones and $\nu=n$.
\item For $\cS^k_+$ the product is $\frac12(XX'+X'X)$, $e$ is the identity matrix and $\nu=k$.
\item For the second-order cone $\{(\mathsf v,\mathsf t):\norm{\mathsf t}\le\mathsf v\}$ the identity is $e=(1,0)$, the eigenvalues are $\mathsf v\pm\norm{\mathsf t}$, and $\nu=2$ in every dimension. The inner product is twice the Euclidean one.
\end{itemize}
For products of cones the ranks add up. The barrier $\varphi(x)=-\log\det x$ has the parameter $\nu$, and $-\nabla\varphi(x)=x^{-1}$. In the frame $d$ the variables $\xi$ and $\sigma$ of \eqref{eq:scale} are the images of $x$ and $s/\tau$ under two automorphisms of the cone that are inverse to each other and map $d$ and $d^{-1}$, respectively, to $e$; for
matrices $\xi=d^{-1/2}xd^{-1/2}$ and $\sigma=\frac1\tau d^{1/2}sd^{1/2}$. In these coordinates $g$ is again $-\log\det$ up to a constant. The equation $\xi-\xi^{-1}=z$ has the solution $\xi=\frac12\big(z+(z^2+4e)^{1/2}\big)$, so
\begin{equation}\label{eq:Fsym}
F(z)=(z^2+4e)^{1/2},\qquad z_0=0 .
\end{equation}
One spectral decomposition of $z$ gives $F(z)$.

\subsection{The start}

We use the homogeneous self-dual embedding of \cite{YTM94}, which was extended to semidefinite programs in \cite{dKRT97}. It makes the identity a point of the central path. Let $\bar b=b-Ae$, $\bar c=c-e$ and $\gamma=\ip ce+1$. The variables are $x$ and $\lambda\in\R$, the free variables $y\in\R^m$ and $\theta\in\R$, and the slacks $s$ and $\mu\in\R$. The equations are
\begin{equation}\label{eq:hsd}
\begin{aligned}
Ax-b\lambda+\bar b\,\theta&=0,\\
-A^\top y+c\lambda-\bar c\,\theta&=s,\\
b^\top y-\ip cx+\gamma\,\theta&=\mu,\\
-\bar b^\top y+\ip{\bar c}x-\gamma\,\lambda&=-(\nu+1).
\end{aligned}
\end{equation}

\begin{lemma}[The embedding]\label{lem:hsd}
Let $\cL$ be the set of all pairs $\big((x,\lambda),(s,\mu)\big)$ that satisfy \eqref{eq:hsd} for some $y$ and $\theta$. Then $\cL$ is a skew affine space whose dimension is that of $(x,\lambda)$, $\theta$ and $y$ are determined by the pair, and on $\cL$
\begin{equation}\label{eq:hsdgap}
\ip xs+\lambda\mu=(\nu+1)\,\theta,\qquad \ip e{x+s}+\lambda+\mu=(\nu+1)(1+\theta).
\end{equation}
For the cone $K\times\R_+$ with the barrier $-\log\det x-\log\lambda$ of parameter $\nu+1$, the $1$-centre is $\big((e,1),(e,1)\big)$. If $\rho$ is as in \autoref{thm:sym}, then the $\tau$-centre has $\theta=\tau$ and $\lambda\ge1/\rho$ for all $0<\tau\le1$.
\end{lemma}
\begin{proof}
The coefficient matrix of $(y,x,\lambda,\theta)$ in \eqref{eq:hsd} is skew-symmetric. So two solutions satisfy $\ip{x-x'}{s-s'}+(\lambda-\lambda')(\mu-\mu')=0$, and the product of \eqref{eq:hsd} with $(y,x,\lambda,\theta)$ is the first equation of \eqref{eq:hsdgap}. The point $y=0$, $x=s=e$, $\lambda=\mu=\theta=1$ solves \eqref{eq:hsd}. The first of these facts for
this solution and another one gives the second equation of \eqref{eq:hsdgap}. By the first equation $\theta$ is a function of the pair, and then $y$ is one, because $A$ has full row rank.

The vectors $(y,x,\lambda,\theta)$ that satisfy the first and the last line of \eqref{eq:hsd} form an affine space. These are $m+1$ consistent equations. They are independent, as follows. Let $q\in\R^m$ and $q_0\in\R$ be the multipliers of a combination that vanishes identically. Its coefficients at $x$, $y$ and $\lambda$ give $A^\top q+q_0\bar c=0$, $q_0\bar b=0$ and $b^\top q+q_0\gamma=0$. If $q_0=0$,
then $q=0$. Otherwise let $q_0=1$. Then $\bar b=0$ and $\bar c=-A^\top q$, so $b^\top q=\ip{A^\top q}e=-\ip{\bar c}e=\nu-\ip ce$ and $b^\top q+\gamma=\nu+1\ne0$, a contradiction. So the dimension is $m+\dim x+2-(m+1)=\dim x+1$.

The stated $1$-centre satisfies $s=x^{-1}$ and $\mu=\lambda^{-1}$. The centres exist by \autoref{lem:exist}. At the $\tau$-centre $\ip xs+\lambda\mu=(\nu+1)\tau$, so $\theta=\tau$. Finally let $\hat\lambda=(\nu+1)/\rho$. Then $\hat x=\hat\lambda x^\star$, $\hat s=\hat\lambda s^\star$, $\hat y=\hat\lambda y^\star$ with $\hat\mu=\hat\theta=0$ solve \eqref{eq:hsd}: the first three lines are the
feasibility and the equality of the optimal values, and with them the last line becomes $\ip e{\hat x+\hat s}+\hat\lambda=\nu+1$. For this solution and the $\tau$-centre $(x,\lambda,s,\mu)$ the skew-symmetry gives
$(\nu+1)\tau=\ip x{\hat s}+\ip{\hat x}s+\hat\lambda\mu\ge\hat\lambda\mu=\hat\lambda\tau/\lambda$. Hence $\lambda\ge\hat\lambda/(\nu+1)=1/\rho$.
\end{proof}

\paragraph{A frame of the embedding.} Let the frame have the part $d\in\interior K$ and the number $\delta>0$, and let $H=\nabla^2\varphi(d)$. For a given $w=F(z)$ with the parts $w_1$ and $w_2\in\R$, an application of $\Gamma$ asks for the pair in $\cL_d$ with the sum $w$; then $\Gamma w+h$ is its difference. The equations for the sum are
\[
H^{1/2}x+\tfrac1\tau H^{-1/2}s=w_1,\qquad \tfrac\lambda\delta+\tfrac{\delta\mu}\tau=w_2 .
\]
Insert $s$ from the second line of \eqref{eq:hsd} into the first of them and solve for $x$. The first line of \eqref{eq:hsd} then becomes a linear system for $y$ with the matrix $AH^{-1}A^\top$ and right sides for $w_1$, $\lambda$ and $\theta$. The third line gives $\mu$, and the last line and the equation for $w_2$ become two equations for $\lambda$ and $\theta$. So a frame needs one factorization, of
$AH^{-1}A^\top$, and the solutions for the right sides of $\lambda$ and $\theta$ are computed once. An iteration solves one linear system with this matrix.

\subsection{Proof of \autoref{thm:sym}}

Start with $d=(e,1)$, which is the $1$-centre, so $D_1(d)=0$. Let $\kappa=1+\log\nu$ and apply \autoref{thm:step}, with the parameter $\nu+1$ in the place of $\nu$ and $E=\kappa(\nu+1)$, for the targets $\tau_j=\kappa^{-j}$. After each step \autoref{lem:round} gives a pair $\big((x,\lambda),(s,\mu)\big)\in\cL$, and \eqref{eq:hsdgap} gives its $\theta$. Stop when
$\theta/\lambda\le\varepsilon$, and return $x/\lambda$, $y/\lambda$, $s/\lambda$.

\emph{Correctness.} Divide the first three lines of \eqref{eq:hsd} by $\lambda$. The result is
\[
A\tfrac x\lambda-b=-\tfrac\theta\lambda\,\bar b,\qquad c-A^\top\tfrac y\lambda-\tfrac s\lambda=\tfrac\theta\lambda\,\bar c,\qquad
\ip c{\tfrac x\lambda}-b^\top\tfrac y\lambda=\tfrac{\theta\gamma-\mu}\lambda\le\tfrac\theta\lambda\,(1+|\ip ce|),
\]
where we used $\mu>0$ and $\theta>0$. This is the claim.

\emph{The number of steps.} Compare the pair with the $\tau$-centre $\big((x_\tau,\lambda_\tau),(s_\tau,\mu_\tau)\big)$ by \autoref{lem:round}. The square of the norm at the centre has the term $(\lambda-\lambda_\tau)^2/\lambda_\tau^2$, so $\lambda\ge0.74\,\lambda_\tau\ge0.74/\rho$. In the coordinates in which the two parts of the centre are the identity of $K\times\R_+$, the two
parts of the pair differ from it by vectors of norm at most $0.26$, so $(\nu+1)\theta/\tau\le(\nu+1)+0.52\sqrt{\nu+1}+0.07\le1.5\,(\nu+1)$. Hence $\theta/\lambda\le2.1\,\rho\tau$, and the method stops at the latest when $\tau_j\le\varepsilon/(2.1\rho)$. The number of steps is at most $2+\log(2.1\rho/\varepsilon)/\log\kappa$.

\emph{Frames and iterations.} A step has $O(\log\log\kappa\nu)=O(\log\kappa)$ frames, and $\log\kappa=O(\log\log\nu)$. So the total number of frames is $O(\log\frac\rho\varepsilon+\log\log\nu)$. Every frame has $O(\kappa\nu)=O(\nu\log\nu)$ iterations. \qed

\subsection{Semidefinite programs: proof of \autoref{cor:sdp}}

Let $K=\cS^k_+$, $\cA X=(\tr A_iX)_i$ and $\cA^*y=\sum_iy_iA_i$. Let $P\in\cS^k$ be the matrix part of the frame. Then $H^{-1}U=PUP$, and the matrix of the frame is $M=AH^{-1}A^\top=(\tr(A_iPA_jP))_{ij}$. By the description above, an iteration takes one spectral decomposition, one linear system with the factorized matrix $M$, and $O(1)$ applications of $\cA$, $\cA^*$ and products of matrices of order $k$, in total $O(mk^2+m^2+k^3)$ operations. The matrix $M$ and its factorization take $O(mk^3+m^2k^2+m^3)$ operations, and $m^3\le m^2k^2$ because $m\le k^2$. So a frame with its iterations takes
\[
O\big(mk^3+m^2k^2+k\log k\,(mk^2+m^2+k^3)\big)=O\big(m^2k^2+(mk^3+k^4)\log k\big)
\]
operations. \qed

\section{Experiments}\label{sec:exp}

We ran a practical variant of the method of \autoref{sec:sym} on random semidefinite programs with $m=\lfloor k(k+1)/4\rfloor$ constraints and dense Gaussian matrices $A_i$, in double precision, from the identity and without a feasibility phase. Half of the instances have a planted optimal pair of ranks $k/2$ and $k/2$, so that the optimal value is known; in the other half $b$ and $C$
come from random positive definite $X$ and $S$. The factor $\kappa$ was fixed. In every frame we ran $\lceil10E\rceil$ evaluations of $N$ with $E=\frac{(\kappa-1)^2}\kappa(k+1)$, or only $31$. A step ended when the pair in $\cL$ computed from the last iterate as in \autoref{lem:round} satisfied
\[
\Big(\norm{x^{1/2}sx^{1/2}/\tau-I}_F^2+(\lambda\mu/\tau-1)^2\Big)^{1/2}<0.1 ,
\]
and the method ended when $\tau/\lambda\le\varepsilon=10^{-7}$.

\begin{table}[ht]
\caption{Number of factorizations until $\tau/\lambda\le10^{-7}$; means over six instances for every $k$. In parentheses: the total number of evaluations of $N$. The second row of the head is the number of evaluations per frame.}\label{tab:exp}
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
 & \multicolumn{2}{c}{$\kappa=2$} & \multicolumn{2}{c}{$\kappa=10$} & $\kappa=100$\\
$k$ & $\lceil10E\rceil$ & $31$ & $\lceil10E\rceil$ & $31$ & $31$\\
\midrule
$4$ & 25.3 (633) & 25.2 (780) & 15.8 (6412) & 16.0 (496) & 10.3 (320)\\
$8$ & 26.8 (1208) & 27.5 (852) & 16.7 (12150) & 17.2 (532) & 12.0 (372)\\
$12$ & 26.8 (1744) & 30.7 (951) & 17.0 (17901) & 17.5 (542) & 12.3 (382)\\
\bottomrule
\end{tabular}
\end{table}

\autoref{tab:exp} shows the counts. With $\kappa=2$ and $\lceil10E\rceil$ evaluations, all long steps but one took a single factorization; with $31$ evaluations and $k=12$ the average was $1.1$. Larger factors $\kappa$ needed fewer factorizations in total. For $\kappa\le10$ the residuals of the equations were at most $1.1\,\varepsilon$ in the normalization of \autoref{thm:sym}. For
$\kappa=100$ and $k\ge8$, rounding errors raised them to at most $13\,\varepsilon$ on the instances without planted solutions. On the instances with a known optimal value the relative error of the objective was at most $10^{-6}$.

We also ran the method with the numbers of frames and iterations fixed in advance as in \autoref{thm:step}, with $\kappa=2+\log(\nu+1)$, on eight small semidefinite programs with $\varepsilon=10^{-5}$ and on six products of second-order cones and half-lines. All semidefinite programs met the three bounds of the theorem. Of the second-order cone programs, three missed a bound in double precision, one of them by $9\,\%$; the other two
met all bounds when they were run with $40$ digits.

Finally we checked the lemmas one by one. \autoref{lem:energy} was compared with independently computed centres for semidefinite, second-order cone, orthant and box barriers and for relations that are not skew, in $96$ instances; the equality holds up to rounding in the skew cases. For the orthant we searched for instances with a slow long step: for $\nu=10^6$ and at most
five groups of equal coordinates, the worst long step found needed $6$ frames with $16$ iterations each. So the observed number of iterations is far below the bound $O(\nu)$.

\section{Related work and open problems}\label{sec:related}

\paragraph{Long steps.} Long-step methods for general barriers go back to \cite{NN94}, with $O(\nu)$ Newton steps and as many factorizations for a constant factor in $\tau$. Nesterov and Nemirovskii \cite[Section~8.3]{NN94} also follow the path of linear and convex quadratic programs by first-order methods and, for linear programs, by a contractive fixed-point iteration, in a metric close to the current Hessian; for $m$ inequalities and $O(m)$ variables their best step has the factor
$1+O(m^{-1/3})$. For linear programs, Jiang, Kyng and Z\"ocklein \cite{JKZ26} and Song \cite{Song26} showed independently that logarithmically many inversions suffice. In \cite{JKZ26} the next centre is the root of $a=\Gamma F(a)+h$ with $F(a)=\sqrt{a^2+4}$, and their equation~(3) contains the equality of \autoref{lem:energy} for the orthant, as a sum over coordinates. They first analyse the full fixed-point iteration, with the bound $O(n^2\log n)$ for a long step \cite[Section~2.2]{JKZ26}, and then solve the
equation by randomized coordinate mirror descent in time $\Otil(n^2)$. \cite{Companion,LiERM} extend the second method to monotone complementarity problems and to products of convex sets of bounded dimension. \autoref{lem:energy} gives $O(n)$ full iterations per frame for the orthant. Its proof uses no coordinates, and so it holds for every barrier.

\paragraph{Operator splitting.} $N$ is the Peaceman--Rachford operator for the barrier problem in the metric of the frame. Pereira and Goulart \cite{PG26} describe interior-point methods and splitting methods in one framework of this kind and prove local convergence rates. The method ABIP \cite{ABIP,ABIPplus} solves the barrier problems by ADMM with one factorization in total; its number of
iterations grows polynomially in $1/\varepsilon$ and with norms of the data. A change of the frame costs a factorization and makes the number of iterations independent of both. Halpern's iteration is from \cite{Halpern67}, its sharp residual bound from \cite{Lieder21}.

\paragraph{Semidefinite programs.} The fastest algorithms in theory take about $\sqrt\nu$ short steps, up to logarithmic factors, and make a step cheap. Jiang, Kathuria, Lee, Padmanabhan and Song \cite{JKLPS20} update the matrix $M$ by matrices of low rank, and Huang, Jiang, Song, Tao and Zhang \cite{HJSTZ22} also its inverse. One can check that with classical matrix algebra such updates give the time of
\autoref{cor:sdp} as well, up to polylogarithmic factors. The exponent of matrix multiplication is $\omega=\frac94$ \cite{OpenAI26ub,OpenAI26eq}, and with fast matrix multiplication the time of \cite{HJSTZ22} for $m=\Theta(k^2)$ is $m^{9/4+o(1)}$. Song and Zhang \cite{SZ26a} construct a barrier with parameter $\Otil(m)$ for $m\le k$, which reduces the number of steps to $\Otil(\sqrt m)$, and reach the time
$k^{\omega+o(1)}+k^2m^{3/2+o(1)}$. In \cite{SZ26} they solve programs with $m=\Theta(k)$ in time $k^{13/4+o(1)}$, with the logarithmic barrier and $\Otil(\sqrt k)$ steps; random sampling and the reuse of matrix products make an average step cheaper than reading the data. These works reduce the cost of a step, and \autoref{thm:main} reduces the number of factorizations. With fast matrix multiplication
the first approach gives better times: our iterations alone cost $\Otil(k^4)$ for $m=\Theta(k)$ and $\Otil(k^5)$ for $m=\Theta(k^2)$. Yamashita and Yang \cite{YY26} use one factorization per step of a predictor-corrector method with long steps; the number of steps is $O(k\log(1/\varepsilon))$.

\paragraph{Open problems.}
\begin{enumerate}
\item \emph{The number of iterations.} A long step takes $O(\nu)$ iterations per frame by \autoref{thm:main}, and the experiments suggest much less. Is $\Otil(\sqrt\nu)$ possible, still with $O(\log\log\nu)$ frames? For semidefinite programs with $m=\Theta(k^2)$ and $\omega=\frac94$ this would bring the time to $m^{9/4+o(1)}$. A bound that is polylogarithmic in $\nu$ for every linear program is unlikely even
when $\log(\rho/\varepsilon)$ is polylogarithmic: an iteration and a factorization have polylogarithmic parallel depth, and already the approximate solution of linear programs is P-complete \cite{Serna91}.
\item \emph{One frame per step.} For the orthant $O(1)$ inversions per long step suffice \cite{JKZ26}. Is the factor $\log\log\nu$ needed for general barriers?
\item \emph{Partial updates.} An iteration applies $\Gamma$ to a full vector. Is there a solver for semidefinite programs that changes a few eigenvectors at a time, with total work $\Otil(k^4)$ per factorization?
\item \emph{Few constraints.} For $m<k$ the barrier of \cite{SZ26a} has the smaller parameter $\Otil(m)$. Is there a fixed-point scheme with $\Otil(m)$ cheap iterations per frame in this case?
\item \emph{Other barriers.} For hyperbolicity cones and for the universal barrier the proximal map has no closed form. How accurately and how fast can it be evaluated?
\end{enumerate}

\paragraph{Methodology.} This paper was produced with AI systems under the direction of the author. Claude (Anthropic), used through Claude Code, derived the results, wrote the proofs, the text and the code, ran the experiments and searched the literature. Separate instances of Claude examined the proofs and the literature. The proofs have not been checked by an independent human expert.

\bibliographystyle{alpha}
\bibliography{refs}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{{Ope}26b}

\bibitem[BC17]{BC17}
Heinz~H. Bauschke and Patrick~L. Combettes.
\newblock {\em Convex Analysis and Monotone Operator Theory in {H}ilbert
  Spaces}.
\newblock CMS Books in Mathematics. Springer, second edition, 2017.

\bibitem[DFG{\etalchar{+}}25]{ABIPplus}
Qi~Deng, Qing Feng, Wenzhi Gao, Dongdong Ge, Bo~Jiang, Yuntian Jiang, Jingsong
  Liu, Tianhao Liu, Chenyu Xue, Yinyu Ye, and Chuwen Zhang.
\newblock An enhanced alternating direction method of multipliers-based
  interior point method for linear and conic optimization.
\newblock {\em INFORMS Journal on Computing}, 37(2):338--359, 2025.

\bibitem[dKRT97]{dKRT97}
Etienne de~Klerk, Cornelis Roos, and Tam{\'a}s Terlaky.
\newblock Initialization in semidefinite programming via a self-dual
  skew-symmetric embedding.
\newblock {\em Operations Research Letters}, 20(5):213--221, 1997.

\bibitem[FK94]{FK94}
Jacques Faraut and Adam Kor{\'a}nyi.
\newblock {\em Analysis on Symmetric Cones}.
\newblock Oxford Mathematical Monographs. Oxford University Press, 1994.

\bibitem[Hal67]{Halpern67}
Benjamin Halpern.
\newblock Fixed points of nonexpanding maps.
\newblock {\em Bulletin of the American Mathematical Society}, 73(6):957--961,
  1967.

\bibitem[HJS{\etalchar{+}}22]{HJSTZ22}
Baihe Huang, Shunhua Jiang, Zhao Song, Runzhou Tao, and Ruizhe Zhang.
\newblock Solving {SDP} faster: A robust {IPM} framework and efficient
  implementation.
\newblock In {\em 63rd Annual IEEE Symposium on Foundations of Computer Science
  (FOCS)}, pages 233--244, 2022.

\bibitem[JKL{\etalchar{+}}20]{JKLPS20}
Haotian Jiang, Tarun Kathuria, Yin~Tat Lee, Swati Padmanabhan, and Zhao Song.
\newblock A faster interior point method for semidefinite programming.
\newblock In {\em 61st Annual IEEE Symposium on Foundations of Computer Science
  (FOCS)}, 2020.
\newblock arXiv:2009.10217.

\bibitem[JKZ26]{JKZ26}
Shunhua Jiang, Rasmus Kyng, and Gernot Z{\"o}cklein.
\newblock Solving linear programs in truly matrix multiplication time.
\newblock arXiv:2612.24403, 2026.

\bibitem[Li26a]{LiERM}
Xiaoyu Li.
\newblock Empirical risk minimization with logarithmically many matrix
  inversions.
\newblock hexagon:2612.13602, 2026.

\bibitem[Li26b]{Companion}
Xiaoyu Li.
\newblock Monotone complementarity in matrix multiplication time: Long-step
  interior-point methods beyond linear programming.
\newblock alphaXiv, doi:10.83249/ca18-r227, 2026.

\bibitem[Lie21]{Lieder21}
Felix Lieder.
\newblock On the convergence rate of the {H}alpern-iteration.
\newblock {\em Optimization Letters}, 15(2):405--418, 2021.

\bibitem[LMYZ21]{ABIP}
Tianyi Lin, Shiqian Ma, Yinyu Ye, and Shuzhong Zhang.
\newblock An {ADMM}-based interior-point method for large-scale linear
  programming.
\newblock {\em Optimization Methods and Software}, 36(2--3):389--424, 2021.

\bibitem[Min62]{Minty62}
George~J. Minty.
\newblock Monotone (nonlinear) operators in {H}ilbert space.
\newblock {\em Duke Mathematical Journal}, 29(3):341--346, 1962.

\bibitem[NN94]{NN94}
Yurii Nesterov and Arkadii Nemirovskii.
\newblock {\em Interior-Point Polynomial Algorithms in Convex Programming}.
\newblock Society for Industrial and Applied Mathematics, 1994.

\bibitem[{Ope}26a]{OpenAI26eq}
{OpenAI}.
\newblock The matrix multiplication exponent is nine fourths.
\newblock OpenAI Math Release preprint, \url{https://github.com/openai/math},
  November 2026.

\bibitem[{Ope}26b]{OpenAI26ub}
{OpenAI}.
\newblock An upper bound of 9/4 for the matrix multiplication exponent.
\newblock OpenAI Math Release preprint, \url{https://github.com/openai/math},
  October 2026.

\bibitem[PG26]{PG26}
Gabriel~Berk Pereira and Paul~J. Goulart.
\newblock A unified view of operator splitting and interior-point methods.
\newblock arXiv:2611.31084, 2026.

\bibitem[Sau20]{Saunderson20}
James Saunderson.
\newblock Limitations on the expressive power of convex cones without long
  chains of faces.
\newblock {\em SIAM Journal on Optimization}, 2020.
\newblock arXiv:1902.06401.

\bibitem[Ser91]{Serna91}
Maria Serna.
\newblock Approximating linear programming is log-space complete for {P}.
\newblock {\em Information Processing Letters}, 37(4):233--236, 1991.

\bibitem[Son26]{Song26}
Zhao Song.
\newblock Solving linear programs in the matrix multiplication time.
\newblock arXiv:2611.07980, 2026.

\bibitem[SZ26a]{SZ26a}
Zhao Song and Ruizhe Zhang.
\newblock A matrix {L}ee--{S}idford barrier and faster semidefinite
  programming.
\newblock arXiv:2611.30757, 2026.

\bibitem[SZ26b]{SZ26}
Zhao Song and Ruizhe Zhang.
\newblock Semidefinite programming faster than $n^{3.5}$.
\newblock arXiv:2612.33657, 2026.

\bibitem[YTM94]{YTM94}
Yinyu Ye, Michael~J. Todd, and Shinji Mizuno.
\newblock An ${O}(\sqrt{n}{L})$-iteration homogeneous and self-dual linear
  programming algorithm.
\newblock {\em Mathematics of Operations Research}, 19(1):53--67, 1994.

\bibitem[YY26]{YY26}
Makoto Yamashita and Yaguang Yang.
\newblock A one-factorization predictor-corrector long-step arc-search method
  and a curvature-amplified variant for semidefinite programming with a
  homogeneous self-dual embedding.
\newblock arXiv:2609.34275, 2026.

\end{thebibliography}
\end{document}